\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz,xcolor}
\usetikzlibrary{positioning,arrows.meta}
\definecolor{ink}{HTML}{153F53}
\definecolor{sea}{HTML}{006D70}
\definecolor{rust}{HTML}{AC4922}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\hypersetup{pdftitle={Avoiding One Star in a Random Spanning-Tree Walk},pdfauthor={Saman Farhat}}
\newcommand{\Om}{\Omega}
\newcommand{\NN}{\mathcal N}
\newcommand{\PP}{\mathcal P}
\newcommand{\RR}{\mathcal R}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Avoiding One Star in a Random Spanning-Tree Walk}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Avoiding One Star in a Random Spanning-Tree Walk},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Avoiding One Star in a Random Spanning-Tree Walk}{Saman Farhat}

\begin{abstract}
Before each random update of a spanning tree, a controller moves
$q$ blockers among the edges outside the tree. Each blocker must
move to a different edge sharing an endpoint with its old one.
The destinations must be distinct and cannot enter the tree in
that round. A placement wins if the controller can ensure, with
probability one, that play continues forever, one designated star
occurs only finitely often and every other spanning tree occurs
infinitely often. On the complete graph with $n\ge5$ vertices,
every initial placement wins for $2\le q\le\binom{n-1}{2}-1$.
On a wheel with $k\ge4$ rim vertices, the controller can choose
a winning placement for every initial tree when $q$ is even and
$2\le q\le k-\lfloor k/4\rfloor$. For either graph no placement
wins at any excluded count. For two blockers on a wheel,
a given placement wins exactly when one legal move can put
the blockers on edges that meet. For fixed $q$ we give polynomial
mixing bounds for the tree and the occupied set under a specified
policy.
\end{abstract}

\section{One forbidden tree}\label{sec:intro}

Two blockers on edges that meet can keep both edges unavailable
forever. They simply swap places at every step. Suppose a spanning
tree changes by random edge exchanges and cannot use a blocked
edge. By keeping one edge of a given star blocked, we can keep
the star out of the walk. But we also lose every other tree that
uses that edge.

Can we exclude just the star? Consider a tree obtained from it
by replacing one edge. To prevent an immediate return to the
star, we have to block the missing edge. At the next such tree,
a different edge may be missing.
How can we change the blocked edge as the tree itself changes
at random?

We allow the star to occur, even at the start, provided it
eventually disappears and every other spanning tree returns
infinitely often. On complete graphs with at least five
vertices, two blockers suffice from any initial placement.
On a wheel, two placements on the same tree can give different
answers.

\subsection{The walk}\label{sec:graphs}

Let $G=(V,E)$ be a finite connected simple graph with $n\ge2$
vertices and $m$ edges. Write $uv$ for the edge joining $u$
and $v$. Two edges are \emph{adjacent} if they are distinct
and share a vertex. A spanning tree is a connected acyclic
subgraph containing every vertex. We identify it with its edge
set and write $\Om(G)$ for all spanning trees of $G$. Each tree
$T$ has $r=n-1$ edges. Its \emph{off-tree edges} form the set
\[
 U(T)=E\setminus T,\qquad c=|U(T)|=m-n+1.
\]
Write $G-B$ for deletion of an edge set $B$ and $G[A]$ for
the subgraph induced by a vertex set $A$. In an edge set,
$-f$ and $+g$ denote removal of $f$ and insertion of $g$.

Fix a vertex $z$ adjacent to every other vertex. The edges
$zv$, called \emph{spokes}, form the designated star $S$.
Deleting $z$ leaves the \emph{rim} $G-z$. Its vertices and edges
are the rim vertices and rim edges. Every tree other than $S$ is
\emph{required}, including any star centered elsewhere.

The \emph{budget} $q$, where $0\le q\le c$, is the exact number
of blockers. A \emph{placement} assigns the $q$ labeled blockers
to distinct edges of $U(T)$. Write $B$ for their occupied set.
An off-tree edge is \emph{free} if no blocker occupies it.
The tree and the placement form the state. In each round the
controller sees the state and acts before any random choice
by Nature.

\begin{enumerate}
\item \emph{The controller moves all blockers.}
Each blocker must go to an adjacent edge of $U(T)$. The moves
are simultaneous and the destinations must be distinct. Swaps
are allowed. With no blockers the empty move is legal. If no
legal move exists, play ends in \emph{deadlock}, denoted by
$\bot$. Write $C$ for the new occupied set.
\item \emph{Nature updates the tree.}
With probability $1/2$ Nature leaves the tree unchanged.
We call this a \emph{hold}. Otherwise it deletes a uniformly
random edge $f\in T$. Among the edges of $G-C$ joining the
two components of $T-f$, it chooses $g$ uniformly and inserts
it. The new tree is $T-f+g$. The choice $g=f$ is allowed.
\end{enumerate}

Once the controller has moved, Nature has $r$ possible deletions
and at most $m$ choices for reinsertion. Thus each specified
feasible exchange has conditional probability at least
\begin{equation}\label{eq:alpha}
                      \alpha=\frac{1}{2rm}.
\end{equation}
A \emph{policy} tells the controller how to
move. It may randomize and use the entire observed history.
A \emph{stationary} policy uses only the current state and
fresh randomness.

\subsection{Who chooses the initial placement?}\label{sec:starts}

A policy \emph{wins}, or \emph{selects the required trees}, if
with probability one play never deadlocks, $S$ occurs only
finitely often and each required tree occurs infinitely often.
A state is \emph{winning} if some policy wins from it.

The initial tree $T_0$ is always given and may be $S$ itself.
We distinguish two questions.
\begin{itemize}
\item With a \emph{chosen placement}, the controller sees $T_0$
and then places the blockers. Can it choose a winning placement
for every $T_0$?
\item With a \emph{supplied placement}, the input specifies the
positions of the blockers as well as $T_0$. Does this state win?
The controller can change the placement only by a legal move.
\end{itemize}

\paragraph{Two supplied blockers.}
The wheel $W_k$ has a cycle of $k$ rim vertices and a center
$z$ joined to each of them. Thus $W_k$ has $k+1$ vertices and
$S$ is the star at its center. Start at $S$ on $W_6$ and name
the rim edges $r_1,\ldots,r_6$ in cyclic order. These six edges
are all the available positions.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
    position/.style={circle,draw=ink,minimum size=6.9mm,inner sep=1pt},
    occupied/.style={position,fill=ink,text=white},
    move/.style={-{Stealth[length=2.4mm]},line width=1pt,sea}]
\foreach \panel/\offset/\other in {1/0/4,2/6.3/3}{
  \begin{scope}[xshift=\offset cm]
    \foreach \i in {1,...,6}{
      \ifnum\i=1 \node[occupied] (p\i) at ({210-60*\i}:1.54) {$r_{\i}$};
      \else
        \ifnum\i=\other \node[occupied] (p\i) at ({210-60*\i}:1.54) {$r_{\i}$};
        \else \node[position] (p\i) at ({210-60*\i}:1.54) {$r_{\i}$};
        \fi
      \fi
    }
    \draw[gray] (p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p1);
    \draw[move] (p1)--(p2);
    \ifnum\panel=1
      \draw[move] (p4)--(p3);
      \draw[rust,very thick] (p2)--(p3);
      \node at (0,-2.25) {A winning pair};
    \else
      \draw[move] (p1)--(p6);
      \draw[move] (p3)--(p2);
      \draw[move] (p3)--(p4);
      \node at (0,-2.25) {A losing pair};
    \fi
  \end{scope}}
\end{tikzpicture}
\caption{Two initial placements at the star of $W_6$. Each circle
represents a rim edge. Neighboring circles represent edges that
meet, and filled circles carry blockers. On the left the two
arrows give one move to adjacent edges. On the right the arrows
give all choices for both blockers. They must choose distinct
destinations.}
\label{fig:starts}
\end{figure}

From $r_1,r_4$ the blockers can move to $r_2,r_3$, which meet.
From $r_1,r_3$ both blockers must move to even-indexed edges.
They can move, for instance, to $r_6,r_4$, but no two distinct
even-indexed edges meet (Figure~\ref{fig:starts}).

Once on $r_2,r_3$, the blockers can swap for as long as needed.
This gives them time to wait for a tree at which they can block
a spoke. From the second start they may still be able to move
for several rounds. Can they count on a later exchange to
bring them together?

Theorem~\ref{prop:wheelpair} answers this question on every
wheel with $k\ge4$. Two blockers win if they can reach adjacent
edges in one legal move. Otherwise every policy has positive
probability of deadlock within six rounds.

\subsection{Results}

In the complete graph $K_n$ every two distinct vertices are
joined by an edge. Here a single policy for each successful
budget works for all placements.

\begin{theorem}[Complete graphs]\label{thm:complete}
Let $n\ge5$ and $c=\binom{n-1}{2}$. For each $2\le q\le c-1$ one
stationary randomized policy selects the required trees of $K_n$ from
every supplied state. At $q=0,1,c$ no policy wins from any state.
\end{theorem}

For wheels we can classify the budgets when the controller
chooses the placement. At each successful budget there are
also supplied placements from which no first move is possible.

\begin{theorem}[Wheels]\label{thm:wheel}
Let $k\ge4$. On $W_k$ a winning placement can be chosen over every
starting tree exactly when $q$ is even and
$2\le q\le k-\lfloor k/4\rfloor$. At each excluded count no policy
wins from any state.
\end{theorem}

On $K_5$, for example, every placement works with two, three,
four or five blockers. On $W_5$ the controller can choose a
winning placement with two or four blockers. Adding a third
blocker to a winning pair makes the task impossible.

The two restrictions on wheels have different causes. A tree
can leave $\lfloor k/4\rfloor$ off-tree edges with no adjacent
off-tree edge. Each must stay empty while that tree is present.
Parity enters at trees one exchange from $S$. There the available
positions form a path. After two blockers have been committed
to keeping the star out, random exchanges can trap an odd
number of the remaining blockers on a shorter path with no
room to move (Section~\ref{app:wheels}).

For $K_n$ with $n\ge5$ we can first route the blockers to a suitable set
of positions if the tree holds. Two moves suffice to reach
any prescribed occupied set of the same size for $q\ge2$,
with a possible third move when $n=5$ and $q=2$
(Lemma~\ref{route}). This leaves us free to choose different
families of sets for different budgets
(Sections~\ref{sec:small}--\ref{sec:saturated}).

The requirement of infinitely many visits says nothing about
their relative frequencies. In Section~\ref{mixing} we give
a policy under which each tree has limiting frequency proportional
to the number of sets in the chosen family that it avoids.
For starts in this family we bound the number of rounds until the
joint distribution of the tree and the occupied set is within a
given error of its limit. For fixed $q$ the bound is polynomial in the number
of edges and the logarithm of the reciprocal error. On $K_n$ the bound extends
to every supplied start in the winning range (Corollary~\ref{entrytime}).

\subsection{Related work}

A leaf of a tree is a vertex incident to just one tree edge.
Bousquet et al.~\cite{reconfiguration} ask whether exchanges can
transform one spanning tree into another under an upper or lower
bound on the number of leaves throughout. On wheels with at
least four rim vertices, Andres, Hochst\"attler and
Merkel~\cite[Theorem~23]{bispanning} start with two complementary
spanning trees of different colors and show how one player can
force the colors to be interchanged. Here Nature chooses each
exchange, and we specify which trees must recur.

The requirement to move at every turn also occurs in Fully
Active Cops and Robbers~\cite{active}, where each player must
move to a neighboring vertex. Here the set of positions itself
changes with the tree. While the tree stays fixed, we can
represent successive moves by a network with a layer for each
time, as in the path planning work of Yu and
LaValle~\cite[Sections~2 and~3.2]{yu}. Their agents may wait
and cannot traverse an edge in opposite directions at the same
time. Our blockers must move and may swap. The short routes
in Appendix~\ref{app:route} depend on the structure of the
edges left after deleting a tree from $K_n$.

Anari et al.~\cite{anari} give the estimate we need when
the occupied set stays fixed. The variance decomposition of
Jerrum et al.~\cite{jstv} lets us separate this contribution
from the effect of changing sets. We first ask where such
changes are possible (Section~\ref{sec:tools}).

\section{Changing the guard}\label{sec:tools}

If we can keep $B$ occupied, the walk can reach any spanning
tree of $G-B$. To reach a tree using an edge of $B$, we must
change the occupied set. At the moment we change from $B$ to
$C$, the current tree must avoid both.

\paragraph{Motions.}
Fix $T$. The \emph{off-tree line graph} $L_T$ has a vertex
for each edge of $U(T)$ and joins two positions when their edges
meet. For instance, $L_S$ on $W_6$ is the cycle in
Figure~\ref{fig:starts}. A walk of length $\ell$ in $L_T$
takes $\ell$ steps between adjacent positions and may revisit
a position.

A \emph{motion} from $B$ to $C$ is a bijection that sends each
edge of $B$ to an adjacent edge of $C$. It is legal at $T$ if
$B,C\subseteq U(T)$. Make a left copy of $B$ and a right copy
of $C$, even if the two sets overlap. Join each source on the
left to its possible destinations on the right. A motion is a
perfect matching in this graph, that is, a choice of edges meeting
each vertex exactly once. For $|B|=|C|$, Hall's
marriage theorem gives the following test. Every subset of sources
must have at least as many distinct destinations as it has sources.

We call $(T,B)$ the \emph{set state}. A \emph{set policy} specifies
the destination set $C$ and leaves us free to choose any motion
witnessing its legality. Once we fix such a motion, we send each
blocker to the edge assigned to its current position. The distribution
of Nature's update depends only on $T$ and $C$. Thus the same set
policy works for every labeling. In ruling out a win we allow the
controller to use the labels and the whole history.

\paragraph{Keeping and changing a set.}
Call $B$ \emph{movable} if it admits a motion to itself. For example,
we can keep both edges of an adjacent pair occupied by swapping
their blockers. We can do this simultaneously for any number of
disjoint pairs of positions. A set is \emph{guarded} if it contains
a spoke. After a move to a guarded set, the next tree must miss
that spoke and so cannot be $S$.

A tree $T$ is \emph{compatible} with $B$ if $T\cap B=\varnothing$.
The set $\Om(G-B)$ of all such trees is the \emph{fiber} of $B$.
It is nonempty exactly when $G-B$ is connected. A family of sets
\emph{covers} $T$ if some member is compatible with $T$.

To change from $B$ to $C$ we need both a motion and a tree at
which to make it. We call $B$ and $C$ \emph{linked} if there is a
motion between them and $G-(B\cup C)$ is connected. The second
condition says exactly that the two fibers have a common tree.
Since we can reverse a motion, the \emph{link graph} of a family,
with an edge between each two distinct linked members, is undirected.

Under a fixed stationary set policy the set states form a Markov
chain, so the current state determines the distribution of the next
one. A region of states is \emph{closed} if the chain cannot leave
it and \emph{irreducible} if each state in it can reach every other
with positive probability. In a finite closed irreducible region
every state recurs almost surely~\cite[Section~2]{mdp}. The following
argument also appears for a prescribed list of occupied sets in
the companion paper~\cite[Proposition~2.3]{covers}. We give the
proof to explain how a common tree lets us change sets.

\begin{lemma}[Connected families]\label{lem:fibers}
Let $\PP$ be a nonempty family of movable $q$-sets with connected
complements and connected link graph. In the region
\[
 \RR(\PP)=\{(T,B):B\in\PP,\ T\in\Om(G-B)\},
\]
a stationary set policy giving positive probability to exactly the
legal destinations in $\PP$ keeps the region closed and makes it
irreducible. Every tree in its fibers recurs almost surely. If every
member is guarded, $S$ never occurs there.
\end{lemma}
\begin{proof}
Fix $B\in\PP$ and a target tree in its fiber. Suppose the current
tree lacks a target edge. Adding this edge would create one cycle,
the \emph{fundamental cycle}, consisting of the new edge and the
tree path between its ends. Some edge on this cycle is absent from
the target, since the target has no cycle. Nature can delete that
edge first and insert the desired edge. The exchange gains one
target edge and loses none. By choosing $B$ again at each round,
we have positive probability of reaching the target in at most
$r$ exchanges.

For a link $BC$, use these exchanges to reach a common tree,
move to $C$ and let Nature hold. Following a path of links and
then making exchanges in the last fiber connects any two set
states in $\RR(\PP)$. Each step has positive probability. Moreover,
every update leaves the tree compatible with the new occupied
set, so the region is closed.

For completeness, fix one target state. From every state choose
a positive-probability path to it, using a self-motion and a hold
for a return to the target itself. Finiteness gives a common upper
bound on the path lengths and a positive lower bound on their
probabilities. Conditional on the past, each successive block of
that many rounds has at least this chance of a visit. The chance
of missing the target forever is therefore zero. Apply this
argument after each integer time and to each of the finitely many
states. Every covered tree then recurs almost surely. A guarded
set excludes $S$ from its whole fiber.
\end{proof}

\paragraph{Changing the guard at a common tree.}
On $K_5$ with $z=0$, take
\[
 B=\{01,02\},\quad C=\{01,03\},\quad
 T_*=\{04,14,24,34\}.
\]
The tree $T_B=T_*-34+03$ avoids $B$ but uses an edge of $C$.
The tree $T_C=T_*-24+02$ avoids $C$ but uses an edge of $B$.
How can the walk pass from one to the other?

With $B$ occupied, Nature can replace $03$ by $34$ and reach
$T_*$. Here both pairs are off the tree. Send $01$ to $03$
and $02$ to $01$. If Nature holds, the tree stays at $T_*$
while the occupied set changes to $C$. Now the blockers can
swap within $C$ and Nature can replace $24$ by the newly
available $02$, reaching $T_C$ (Figure~\ref{fig:linked}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},>=stealth]
\fill[gray!8] (-1.9,0) ellipse (3cm and 1.3cm);
\fill[gray!15] (1.9,0) ellipse (3cm and 1.3cm);
\draw[thick] (-1.9,0) ellipse (3cm and 1.3cm);
\draw[thick,dashed] (1.9,0) ellipse (3cm and 1.3cm);
\node (left) at (-3.1,0) {$T_B$};
\node (mid) at (0,0) {$T_*$};
\node (right) at (3.1,0) {$T_C$};
\draw[->] (left)--node[above,fill=white,inner sep=1pt] {keep $B$} (mid);
\draw[->] (mid)--node[above,fill=gray!15,inner sep=1pt] {keep $C$} (right);
\node at (-2.5,-.75) {$\Om(K_5-B)$};
\node at (2.5,-.75) {$\Om(K_5-C)$};
\node[align=center] at (0,1.85) {At $T_*$ move $B\to C$\\and let the random update hold};
\end{tikzpicture}
\caption{Each oval contains all spanning trees of $K_5$ avoiding
the indicated pair. At the common tree $T_*$, the controller
can change from $B$ to $C$. The first exchange requires $34$
to be free and the second requires $02$ to be free.}
\label{fig:linked}
\end{figure}

\section{Matching blockers in the complement of a tree}\label{sec:hall}

On $K_n$ the controller may have to start with the blockers far
from any set in the chosen family. Suppose for a moment that
Nature keeps the tree fixed. How many motions does it take to
reach a prescribed set of positions? A bound on this number
will give us a chance of entering the family each time Nature
holds for a few rounds.

Fix a spanning tree $T$ of $K_n$. Write $U=U(T)$ and let
$\NN(X)$ be the set of all neighbors in $L_T$ of at least one
member of $X\subseteq U$. An edge cannot be its own neighbor,
but two members of $X$ can be neighbors of each other. Thus
$\NN(X)$ may meet $X$.

Suppose our target omits just $h$ of the $c$ positions. At worst,
all $h$ omissions are neighbors of a given group of sources.
Hall's test will still hold if the group has at least $h$ more
neighbors than sources. We first prove this surplus when
$h\le n-4$.

\begin{lemma}[Tree-complement surplus]\label{lem:hall}
If $n\ge5$, $1\le h\le n-4$, and $\varnothing\ne X\subseteq U$ has $|X|\le c-h$, then
\begin{equation}\label{eq:hall}
|\NN(X)|\ge |X|+h.
\end{equation}
Any two $(c-h)$-subsets of $U$ consequently admit a motion. Every subset of $U$, of any size, has a legal move into $U$.
\end{lemma}
\begin{proof}
Only the edges of $X$ with no neighbor in $X$ fail to contribute
themselves to $\NN(X)$. We count neighbors for such edges first.

An \emph{independent set} $I$ in $L_T$ is a set of positions
no two of which are adjacent. Its $k$ edges in $K_n$ have $2k$
distinct endpoints. For $1\le k\le\lfloor n/2\rfloor$, the number
of edges of $K_n$ meeting these endpoints is
\[
 \binom n2-\binom{n-2k}{2}=k(2n-2k-1).
\]
Discard at most $n-1$ tree edges and the $k$ edges of $I$. Every
remaining edge is a neighbor, so
\[
 |\NN(I)|\ge 2k(n-k-1)-n+1.
\]
Subtracting $k+n-4$ from this bound leaves
\[
 -2k^2+(2n-3)k-2n+5.
\]
This concave quadratic takes its minimum at an endpoint of the
interval. At $k=1$ it vanishes. At $k=\lfloor n/2\rfloor$ it
equals $(2s-5)(s-1)$ for $n=2s$ and $(2s-3)(s-1)$ for $n=2s+1$.
The first case has $s\ge3$ and the second $s\ge2$. Hence
$|\NN(I)|\ge |I|+n-4$.

We also need to know how many positions can separate two parts
of $L_T$. A \emph{separator} is a set $D$ of vertices whose
removal leaves at least two nonempty components. If $D$ separates
$L_T$, the graph $(V,U\setminus D)$ has at least two components
containing edges. Take the vertex set $A$ of one of them. Then
$2\le |A|\le n-2$. Every edge with one endpoint in $A$ and one
outside it belongs to $T$ or to $D$. Counting this cut gives
\[
 |D|\ge |A|(n-|A|)-(n-1)\ge 2(n-2)-(n-1)=n-3.
\]
In particular, $L_T$ is connected, since otherwise the empty set
would separate it.

Now put $I=X\setminus\NN(X)$. If $I$ is nonempty, it is independent
and all its neighbors lie outside $X$. Thus
\[
 |\NN(X)|-|X|=|\NN(X)\setminus X|-|I|
 \ge |\NN(I)|-|I|\ge n-4\ge h.
\]
If $I$ is empty, then $X\subseteq\NN(X)$. When $\NN(X)=U$ the
surplus is $c-|X|\ge h$. Otherwise $\NN(X)\setminus X$ separates
$X$ from $U\setminus\NN(X)$ and has size at least $n-3$.
This proves~\eqref{eq:hall}.

Restricting the destinations to any $(c-h)$-set removes at most
$h$ neighbors of each source subset. Hall's test gives the motion.
For a motion from $U$ to itself, apply the bound with $h=1$ to
every nonempty proper subset. Every position has a neighbor by the
singleton case, so $\NN(U)=U$ as well. Restrict this motion to any
occupied subset to get a legal move. Its image can differ from
the original subset.
\end{proof}

When the target omits many positions, even a single source may
have no neighbor in it. Allowing just one intermediate set
usually suffices.

\begin{lemma}[Routing on a fixed tree]\label{route}
Let $T$ be a spanning tree of $K_n$, with $n\ge5$ and $2\le q\le c$.
Any two $q$-subsets of $U(T)$ can be joined in two motions within
$U(T)$, except that $n=5,\ q=2$ may require three. The bound concerns
occupied sets, with no prescribed matching of labels to targets.
\end{lemma}

Appendix~\ref{app:route} proves the lemma by counting the edges
available for the intermediate motion. To see why we need the
exception, take the path tree $12,23,34,45$ on five vertices.
From $\{24,14\}$ we want to reach $\{14,25\}$. In one motion
$14$ has nowhere to go. In two motions the blocker on $24$
would have to use $14$ or $25$ first, and neither has a neighbor
in the target. Here is a route of length three.
\[
 \{24,14\}\longrightarrow\{14,13\}
 \longrightarrow\{15,13\}\longrightarrow\{14,25\}.
\]

We now let Nature update the tree. For each required tree we
can route the blockers to a member of the family that avoids
the tree. At $S$ we must first wait for a change of tree, since
every member of a guarded family contains a spoke.

\Needspace{11\baselineskip}
\begin{lemma}[Entry from any placement]\label{lem:entry}
On $K_n$ with $n\ge5$ and $2\le q<c$, suppose a family $\PP$
satisfies Lemma~\ref{lem:fibers}, every member is guarded, and every
required tree avoids a member. Put $d=2$ except that $d=3$ when
$(n,q)=(5,2)$. Define
\[
 \rho=\begin{cases}
  1/4 & q\le n-3,\\
  1/(2(n-1))&q> n-3 .
 \end{cases}
\]
There is a stationary policy whose first entry time $\tau$ into
$\RR(\PP)$ satisfies
\[
       \Pr(\tau>(d+1)j)\le (1-\rho\,2^{-d})^j
                    \qquad (j=0,1,\ldots).
\]
Using the policy of Lemma~\ref{lem:fibers} inside gives selection
from every supplied state.
\end{lemma}
\begin{proof}
Outside $\RR(\PP)$ at a tree $T\ne S$, take the first motion of
a shortest route to a compatible member of $\PP$. Break ties
in a fixed order. This rule uses only the current set state.
If the tree changes we simply apply the rule at the new tree.
After a hold the remaining distance has decreased by one.
By Lemma~\ref{route}, $d$ successive holds suffice, so the
conditional probability of entry within $d$ rounds is at least
$2^{-d}$.

At $S$ choose any legal motion by a fixed rule.
Lemma~\ref{lem:hall} ensures that one exists. Since $q<c$,
some rim edge is free after the move. If Nature deletes the
spoke at either endpoint, this rim edge can replace it. Only
reinserting the deleted spoke keeps the star, so the probability
of leaving $S$ is at least
\[
 \frac12\cdot\frac2{n-1}\cdot\frac12=\frac1{2(n-1)}.
\]
When $q\le n-3$, each rim vertex has $n-2>q$ incident rim edges,
so every deletion allows a departure and the bound improves to
$1/4$.

Starting anywhere outside the region, a block of $d+1$ rounds
therefore gives conditional probability at least $\rho\,2^{-d}$
of entry. Iteration proves the tail bound. Once inside, the
policy of Lemma~\ref{lem:fibers} keeps the star out and visits
every required tree infinitely often almost surely.
\end{proof}

\section{Two or three blockers}\label{sec:small}

We can now choose the occupied sets for $K_n$ without worrying
about how the blockers first reach them. For two blockers we
use swaps. For three we use a cyclic permutation of three
pairwise adjacent edges. In both cases we insist on a spoke.

\begin{proposition}\label{prop:small}
For $n\ge5$, for each $q\in\{2,3\}$ one stationary policy selects all trees other than $S$ from every supplied state.
\end{proposition}
\begin{proof}
\emph{Two blockers.}
An adjacent pair containing a spoke has one of the forms
\[
 A_{ab}=\{za,zb\},\qquad M_{ab}=\{za,ab\},
\]
where $a,b$ are distinct rim vertices. The order matters in
$M_{ab}$, since $a$ is the endpoint of the spoke.

Every required tree misses a spoke. If it misses at least two,
we can use the corresponding $A$ pair. If it misses just $za$,
it has only one rim edge. Of the $n-2$ rim edges at $a$, at
least one is therefore available for an $M$ pair with $za$.

To connect the pairs, use the following motions, with $a,b,c$
distinct in the second one.
\[
 M_{ab}\to A_{ab}: (za,ab)\mapsto(zb,za),\qquad
 A_{ab}\to M_{ac}: (za,zb)\mapsto(ac,za).
\]
In each case the union of the two pairs uses at most four
vertices. The star centered at a fifth vertex avoids the union,
so each motion gives a link. The path
$A_{ab},M_{ac},A_{ac}$ changes one endpoint of a spoke pair.
Such changes connect all spoke pairs, and the first motion
attaches every mixed pair to one of them.

\emph{Three blockers.}
The number of spokes determines the possible forms of a guarded
triple of pairwise adjacent edges.
\[
 O_{abc}=\{za,zb,zc\},\quad D_{ab}=\{za,zb,ab\},\quad
 Y_a(b,c)=\{za,ab,ac\}.
\]
With two spokes, the rim edge must join their endpoints. With
one spoke, each rim edge must meet its rim endpoint. All three
forms admit a cyclic permutation.

Let $j$ count the spokes missing from a required tree. The tree
has exactly $j$ rim edges. If $j\ge3$ we use an $O$ triple.
If $j=1$, at least $n-3\ge2$ rim edges are available at the
vertex missing its spoke, giving a $Y$ triple. If $j=2$, let
$a,b$ be the vertices missing their spokes. They cannot both
meet both rim tree edges, since only $ab$ joins them. At one
of the two vertices at least $n-3$ rim edges are again available.

The motions
\begin{align*}
 Y_a(b,c)\to D_{ab}: &(za,ab,ac)\mapsto(zb,za,ab),\\
 D_{ab}\to O_{abc}: &(za,zb,ab)\mapsto(zc,za,zb)
\end{align*}
give links by the same fifth-vertex argument. Interchanging $b$
and $c$ in the first motion connects $D_{ab}$ to $D_{ac}$ through
$Y_a(b,c)$. Any two rim edges can be joined by a sequence of
incident rim edges, so all the $D$ triples are connected. Each
$Y$ and each $O$ links to a $D$.

In each construction the links supply common trees, the family
covers every required tree, and all members are movable and
guarded. Lemma~\ref{lem:entry} gives the claimed policy.
\end{proof}

\section{Concentrating blockers in a clique}\label{sec:cliques}

For larger budgets we can put all the blockers on edges among
a proper subset $A$ of the vertices, with $z\in A$. Any star
centered outside $A$ then avoids every set we use there. We need
enough edges in $A$ to accommodate $q$ blockers outside a given
tree. We also want any two of our $q$-sets in $A$ to admit a
motion. The first requirement puts a lower bound on $|A|$, the
second an upper bound.

A \emph{clique} is a set of pairwise adjacent vertices. Write
$K_A$ for the complete graph on $A$. For the next lemma let
$\kappa=|A|$ and take $\NN$ in the line graph of the whole
clique, with all $\binom\kappa2$ edges as positions.

\begin{lemma}[Clique surplus]\label{lem:clique}
For $\kappa\ge5$ and $\varnothing\ne X\subseteq E(K_\kappa)$,
\[
|\NN(X)|-|X|\ge\min\{2\kappa-5,\binom \kappa2-|X|\}.
\]
If $\binom \kappa2-q\le2\kappa-5$, any two $q$-subsets of $E(K_\kappa)$ admit a motion.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:hall}, separate out $I=X\setminus\NN(X)$.
If $|I|=k\ge1$, the $2k$ endpoints are distinct. Of the
$k(2\kappa-2k-1)$ edges meeting these endpoints, all except the
$k$ edges of $I$ are neighbors outside $X$. Hence
\[
 |\NN(X)|-|X|\ge 2k(\kappa-k-1)-k.
\]
The right side is concave in $k$ and equals $2\kappa-5$ at
$k=1$. At $k=\lfloor\kappa/2\rfloor$ its excess over $2\kappa-5$
is $(2s-5)(s-1)$ for $\kappa=2s$ and $(2s-3)(s-1)$ for
$\kappa=2s+1$. Both are nonnegative.

If $I$ is empty, $X\subseteq\NN(X)$. When every edge is a
neighbor the surplus is exactly $\binom\kappa2-|X|$.
Otherwise let $A'$ be the endpoints of the edges in $X$. An
edge outside $\NN(X)$ has both ends outside $A'$, so
$2\le|A'|\le\kappa-2$. The $|A'|(\kappa-|A'|)\ge2\kappa-4$
edges crossing this cut all lie in $\NN(X)\setminus X$.

For $|X|\le q$ both entries in the minimum are at least
$\binom\kappa2-q$ under the stated hypothesis. This is exactly
the number of positions we discard on restricting the destinations
to the target. Hall's test now gives the motion.
\end{proof}

We will also need two cases on four vertices.

\begin{lemma}[Small cliques]\label{smallclique}
Any two four-edge subsets of $K_4$ admit a motion. Every five-edge subset
is movable.
\end{lemma}
\begin{proof}
In $K_4$ a source misses just itself and the edge disjoint from
it. Thus even one source sees at least two members of a target
of size four or five. Any three or more sources together see the
whole target, since a given target edge misses only two sources.
This verifies Hall's test.
\end{proof}

\begin{proposition}[Intermediate budgets]\label{prop:dense}
There is a stationary selecting policy that works from every supplied state of $K_n$ for $q=4$ when $n\ge5$, and for $5\le q\le\binom{n-2}{2}+1$ when $n\ge6$.
\end{proposition}
\begin{proof}
\emph{Choosing the clique size.}
For $q\ge5$ consider a clique on $b\ge5$ vertices. Put
$d=\binom{b-1}{2}$. A tree uses at most $b-1$ edges of the
clique, leaving at least $d$ positions. We will see how to gain
one more position by choosing which vertex to omit. At the other
end, Lemma~\ref{lem:clique} asks for
$q\ge\binom b2-(2b-5)=d-b+4$. This gives the interval
\[
 I_b=\left[\binom{b-1}{2}-b+4,\ \binom{b-1}{2}+1\right].
\]
We have $I_5=[5,7]$, and $I_{b+1}$ starts at
$\binom b2-b+3=\binom{b-1}{2}+2$, just above $I_b$.
There is a unique $b$ with $q\in I_b$, and the assumed upper
bound gives $b\le n-1$.

For each $b$-set $A$ containing $z$, let $\PP_A$ consist of all
guarded $q$-subsets of $E(K_A)$. Put $\PP=\bigcup_A\PP_A$.
Within one $\PP_A$, Lemma~\ref{lem:clique} gives a motion between
any two members, even from a member to itself. A star centered outside $A$
provides a common tree. Thus each $\PP_A$ is a clique in the
link graph.

\emph{Finding room outside a given tree.}
Take a required tree $T$ and a missing spoke $za$. For $q\le d$
we may use any $A$ containing $a,z$. The forest $T[A]$ has at
most $b-1$ edges, so among the available edges we can choose
$za$ and $q-1$ others.

For $q=d+1$ write the tree path from $a$ to $z$ as
$a=\kappa_0,\kappa_1,\ldots,\kappa_\ell=z$. Since $za$ is
missing, $\ell\ge2$. Choose $A$ to contain $a,z$ and omit
$\kappa_1$, which is possible since $b\le n-1$. The unique
path has been broken, so $T[A]$ has at least two components
and at most $b-2$ edges. This leaves at least
\[
 \binom b2-(b-2)=\binom{b-1}{2}+1=d+1
\]
positions, including $za$.

\emph{Changing the clique.}
Any two $b$-sets containing $z$ can be joined by changing one
vertex at a time. Write two successive sets as
$A=A_0\cup\{v\}$ and $A'=A_0\cup\{v'\}$, with $z\in A_0$.
The common clique has $d$ edges. For $q\le d$ any guarded
$q$-set of these edges belongs to both families.

For $q=d+1$ put $K=E(K_{A_0})$, choose distinct $a,c\in A_0$
and use
\[
 B_*=K\cup\{va\},\qquad C_*=K\cup\{v'c\}.
\]
Send $va$ to $ac$ and $ac$ to $v'c$. Permute the remaining
edges within $K\setminus\{ac\}$ by Lemma~\ref{lem:clique} if
$b-1\ge5$ and by Lemma~\ref{smallclique} if $b-1=4$.
A common tree is
\[
 T^\dagger=\{vv',vc\}\cup\{v'u:u\in V\setminus\{v,v',c\}\}.
\]
Indeed, $v$ joins $v'$ to $c$ and each remaining vertex
attaches directly to $v'$. The tree avoids $va$, $v'c$ and
all edges internal to $A_0$. Thus $B_*$ and $C_*$ give the
needed link.

\emph{Four blockers.}
Take $b=4$, so $d=3$ and $q=d+1$. Lemma~\ref{smallclique}
supplies the motions within each clique. In changing cliques,
$K\setminus\{ac\}$ now consists of two adjacent edges, so we
swap them. Omitting $\kappa_1$ gives the fourth position as
before, even for $n=5$.

In all cases the guarded family covers every required tree and
has connected link graph. Lemma~\ref{lem:entry} completes the
proof.
\end{proof}

\section{Near saturation and the three excluded counts}\label{sec:saturated}

Suppose only $h=c-q$ off-tree edges are free, with $1\le h\le n-4$.
At a fixed tree, Lemma~\ref{lem:hall} now gives a motion
between any two occupied sets of size $q$. We can therefore work with
the trees directly. We want to pass from one required tree to
another by exchanges such that each two successive trees miss
a common spoke. We can block that spoke during the exchange.

A tree one exchange from $S$ has the form $N(a,b)=S-za+ab$ for
a rim edge $ab$. We call it a \emph{near-star}. We record $a$
first because its spoke is missing. The direct exchange from
$N(a,b)$ to $N(b,a)$ changes the missing spoke from $za$ to
$zb$, leaving no spoke absent from both trees. We can first
remove a second spoke and restore it once the exchange is over.

\paragraph{Reversing a near-star on $K_5$.}
Take $z=0$ and rim vertices $1,2,3,4$. To change $N(1,2)$
to $N(2,1)$, first replace $03$ by $34$.
\[
\begin{split}
 \{02,03,04,12\}&\longrightarrow\{02,04,12,34\}\\
 &\longrightarrow\{01,04,12,34\}
 \longrightarrow\{01,03,04,12\}.
\end{split}
\]
Each set is connected and has four edges. The middle exchange
replaces $02$ by $01$ while $03$ is absent. The last exchange
restores $03$ in place of $34$. As Figure~\ref{fig:detour}
shows, we can block $01$, then $03$, then $02$.
With five blockers we must occupy all off-tree edges except
the proposed insertion. Each resulting destination contains
the indicated spoke and is legal by Lemma~\ref{lem:hall}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},>=stealth,scale=.9]
\foreach \panel/\shift in {1/0,2/4,3/8,4/12}{
\begin{scope}[xshift=\shift cm]
\coordinate (z) at (0,0);
\coordinate (a) at (-1,1);\coordinate (b) at (1,1);
\coordinate (c) at (-1,-1);\coordinate (d) at (1,-1);
\draw[very thick] (a)--(b) (z)--(d);
\ifnum\panel<3 \draw[very thick] (z)--(b);\else \draw[very thick] (z)--(a);\fi
\ifnum\panel=1 \draw[very thick] (z)--(c);\else
  \ifnum\panel=4 \draw[very thick] (z)--(c);\else \draw[very thick] (c)--(d);\fi
\fi
\ifnum\panel=1 \draw[dashed] (z)--(a);\fi
\ifnum\panel=2 \draw[dashed] (z)--(a) (z)--(c);\fi
\ifnum\panel=3 \draw[dashed] (z)--(b) (z)--(c);\fi
\ifnum\panel=4 \draw[dashed] (z)--(b);\fi
\foreach \v/\lab in {z/0,a/1,b/2,c/3,d/4}{\node[circle,draw,fill=white,inner sep=1.5pt] at (\v) {$\lab$};}
\end{scope}}
\draw[->] (1.3,0)--node[above] {$01$} (2.7,0);
\draw[->] (5.3,0)--node[above] {$03$} (6.7,0);
\draw[->] (9.3,0)--node[above] {$02$} (10.7,0);
\end{tikzpicture}
\caption{Reversing a near-star on $K_5$ with center $0$.
Solid edges form the current tree and dashed edges are missing
spokes. Each arrow names a spoke absent from both trees in that
exchange, so the controller can block it throughout the exchange.
Other off-tree edges are omitted.}
\label{fig:detour}
\end{figure}

\begin{proposition}\label{prop:saturation}
For $n\ge5$ and $q=c-h$ with $1\le h\le n-4$, one stationary policy selects all trees other than $S$ from every supplied state.
\end{proposition}
\begin{proof}
Let $\PP$ consist of all guarded $q$-sets with connected
complement. At a required tree $T$, we can choose a missing
spoke and any $q-1$ other off-tree edges. Their complement
contains $T$. All members compatible with $T$ are movable
and pairwise linked by Lemma~\ref{lem:hall}.

Consider an exchange from $T$ to $T-f+g$ that leaves some
spoke missing from both trees. This spoke differs from $g$,
so we can include it in a $q$-subset of $U(T)\setminus\{g\}$,
since $q\le c-1$. This set lies in the cliques of compatible
sets for \emph{both} trees. Every member of $\PP$ belongs to
at least one such clique. It remains to connect the required
trees by exchanges of this kind.

If a tree misses at least two spokes, insert one of them and
delete a rim edge on its fundamental cycle. Such an edge exists
because the spokes alone form a tree. A second spoke stays
missing. Repeating this step brings us to a near-star.
For fixed $a$, replacing $ab$ by $ad$ connects $N(a,b)$ to
$N(a,d)$ while keeping $za$ absent. To reverse the order on
$ab$, take two more rim vertices $c,d$, with all four distinct,
and use
\begin{align*}
 N(a,b)&\longrightarrow S-\{za,zc\}+\{ab,cd\}\\
 &\longrightarrow S-\{zb,zc\}+\{ab,cd\}
 \longrightarrow N(b,a).
\end{align*}
In each intermediate tree the edges $ab,cd$ each attach a
vertex missing its spoke to one that retains it. The three
successive common missing spokes are $za,zc,zb$. We can now
change either endpoint of an ordered rim edge, and hence reach
any near-star. Reversing the paths back to the other trees
proves connectivity. Apply Lemma~\ref{lem:entry}.
\end{proof}

The two smallest budgets fail for a reason that applies on
any connected graph. One blocker can prevent a particular
insertion for a round. A hold forces the blocker to give up
that edge on the next move.

\begin{lemma}[Zero or one blocker]\label{lem:one}
On a finite connected simple graph with at least two vertices, for every policy and valid one-blocker start,
\[
\Pr(\text{never }\bot\text{ and some tree is visited only finitely often})=0.
\]
With zero blockers, every tree recurs almost surely.
\end{lemma}
\begin{proof}
Fix a target tree $T_{\rm target}$. As in Lemma~\ref{lem:fibers},
from every tree there is a sequence of at most $r$ exchanges
to $T_{\rm target}$, each gaining a target edge. With no blockers,
each specified exchange has conditional probability at least
$\alpha$ from~\eqref{eq:alpha}.

With one blocker, look at its destination after the controller
moves. If the edge $g$ we want to insert is free, the same bound
applies. If it is blocked, Nature can hold. On the next turn the
blocker must leave $g$ or deadlock. In the former case the tree
has stayed fixed and the desired exchange is available again.
Thus, whatever the history, within two rounds we have probability
at least $\alpha/2$ of taking the next step or reaching $\bot$.

It follows that within $2r+1$ rounds the chance of a visit to
$T_{\rm target}$ or $\bot$ is at least $(\alpha/2)^r$. When
already at the target, one hold or an immediate deadlock suffices.
Starting after any fixed time, the probability that $j$ consecutive
blocks of this length contain neither event is at most
\[
 \bigl(1-(\alpha/2)^r\bigr)^j.
\]
This tends to zero. On a surviving play with only finitely many
visits there would be an integer time after which the target
never appeared. Take the countable union over these times and
then the finite union over target trees. With no blockers,
deadlock is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:complete}]
Proposition~\ref{prop:small} gives $q=2,3$.
Proposition~\ref{prop:dense} gives $q=4$ and, for $n\ge6$,
continues through $\binom{n-2}{2}+1$. Since
\[
 c-(n-4)=\binom{n-2}{2}+2,
\]
Proposition~\ref{prop:saturation} takes us from the next count
through $c-1$. For $n=5$ this last interval consists of $q=5$.

Lemma~\ref{lem:one} excludes $q=0,1$. At $q=c$ every legal
motion leaves all off-tree edges occupied, so Nature must
reinsert any edge it deletes. The tree stays fixed and cannot
visit all the required trees. Lemma~\ref{lem:hall} does allow
the blockers to move forever. Thus at this endpoint eventual
avoidance alone is possible exactly when $T_0\ne S$.
\end{proof}

\section{Parity and capacity on wheels}\label{app:wheels}

Number the rim vertices $1,\ldots,k$ in cyclic order, reading
indices modulo $k$. Write $s_v=zv$ for the spoke at $v$ and
$r_v=v(v+1)$ for the next rim edge. A spanning tree of $W_k$
uses $k$ of the $2k$ edges. Of the $k$ off-tree positions, each
unoccupied one is a \emph{hole}. A placement is \emph{paired}
if we can partition its occupied positions into pairs of adjacent
edges. Swapping within each pair keeps the occupied set fixed.

\paragraph{One tree with two kinds of starts.}
Consider
\[
 T=S-\{s_1,s_4\}+\{r_1,r_3\}.
\]
Vertices $1$ and $4$ are leaves attached to $2$ and $3$,
respectively. The edge $r_2$ lies outside the tree, but its
neighbors $r_1,r_3,s_2,s_3$ all belong to the tree. A blocker
on $r_2$ has no move. On the same tree we can pair $s_1$ with
$s_4$ and take consecutive pairs from $r_4,\ldots,r_k$.
There is room for these pairs for every even $q$ between $2$
and $k-1$.
We will see that these paired placements win throughout the
range of Theorem~\ref{thm:wheel}. Thus even at a successful
count some supplied placements are deadlocked at the outset.

This example shows how a tree can leave too few usable positions.
There is a second obstruction even with many holes. Random
exchanges can confine an odd number of blockers to a path and
then remove all the holes on that path.

\subsection{Why an odd budget fails}

Take a near-star $N(a,x)=S-s_a+ax$, with $x$ a rim neighbor of
$a$. Write $\bar x$ for its other rim neighbor and list the rim
path avoiding $a$ as $u_1=\bar x,\ldots,u_{k-1}=x$. Name the
rim edges in order by
\[
 e_0=a\bar x,\qquad e_i=u_i u_{i+1}\quad(1\le i\le k-2),
 \qquad e_{k-1}=ax.
\]
Of these, only $e_{k-1}$ is in the tree. The off-tree line
graph is the path
\[
 s_a,\ e_0,\ e_1,\ \ldots,\ e_{k-2}.
\]
Figure~\ref{fig:wheel} shows the path on $W_5$. The controller
has a reason to occupy both of the first two positions. Leaving $s_a$ free allows an immediate return to $S$.
Leaving $e_0$ free lets Nature change the tree so that no blocker
can occupy $s_a$ on the next move.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.05,every node/.style={font=\small}]
\begin{scope}
\coordinate (z) at (0,0);\coordinate (v1) at (0,2);
\coordinate (v2) at (-1.9,.65);\coordinate (v3) at (-1.2,-1.65);
\coordinate (v4) at (1.2,-1.65);\coordinate (v5) at (1.9,.65);
\draw[very thick] (v1)--node[above left]{$r_1:12$}(v2);
\draw (v2)--node[left]{$r_2:23$}(v3);
\draw[thick,dashed] (v3)--node[below]{$r_3:34$}(v4);
\draw (v4)--node[right]{$r_4:45$}(v5);
\draw[thick,dashed] (v5)--node[above right]{$r_5:51$}(v1);
\draw[thick,dashed] (z)--node[right]{$s_1$}(v1);
\draw[very thick] (z)--node[above]{$s_2$}(v2);
\draw[very thick] (z)--node[left]{$s_3$}(v3);
\draw[very thick] (z)--node[right]{$s_4$}(v4);
\draw[very thick] (z)--node[above]{$s_5$}(v5);
\foreach \v in {1,2,3,4,5}{\node[circle,fill=white,draw,inner sep=2pt] at (v\v) {$\v$};}
\node[circle,fill=white,draw,inner sep=2pt] at (z) {$z$};
\node at (0,-2.45) {Near-star on $W_5$};
\end{scope}
\begin{scope}[xshift=6cm]
\foreach \name/\yy in {s_1/2,r_5/1.1,r_4/.2,r_3/-.7,r_2/-1.6}{\coordinate (\name) at (0,\yy);}
\draw (s_1)--(r_5)--(r_4)--(r_3)--(r_2);
\foreach \name in {s_1,r_5,r_3}{\node[draw,fill=gray!25,minimum width=1.15cm] at (\name) {$\name$};}
\foreach \name in {r_4,r_2}{\node[draw,fill=white,minimum width=1.15cm] at (\name) {$\name$};}
\node[right] at (.7,2) {occupied};\node[right] at (.7,1.1) {occupied};
\node[right] at (.7,.2) {free};\node[right] at (.7,-.7) {occupied};\node[right] at (.7,-1.6) {free};
\node[align=center] at (.3,-2.45) {Off-tree line graph};
\end{scope}
\end{tikzpicture}
\caption{The tree $S-s_1+r_1$ on $W_5$ and the path formed by
its off-tree positions. Thick solid edges belong to the tree.
Dashed edges are occupied and thin solid edges are free. If
Nature holds, keeping $s_1$ and $r_5$ occupied forces a swap.
The third blocker can then move only from $r_3$ to $r_4$ or $r_2$.}
\label{fig:wheel}
\end{figure}

If Nature holds and both positions stay occupied, their blockers
have to swap. We call this \emph{pinning} the two blockers.
When $q$ is odd, an odd number of blockers remain on
$e_1,\ldots,e_{k-2}$. Call a run of consecutive off-tree rim
edges \emph{sealed} if none of its edges has an off-tree neighbor
outside the run. Once a run is sealed, its blockers must move
within it as long as the tree stays fixed. We show how a sequence
of exchanges can seal an odd group in successively shorter runs.

\begin{lemma}[Pinning and sealing]\label{lem:odd}
Let $3\le q\le k-1$ be odd. Put $h=k-q$ and
$L=3+\lceil\log_2 h\rceil$. At every visit to a near-star, conditional
on the history so far, the probability of reaching $S$ or $\bot$ within
$L$ rounds is at least $(4k^2)^{-L}$. This holds under every randomized
history-dependent policy. In particular, the probability of surviving,
visiting that near-star infinitely often and eventually avoiding $S$
is zero.
\end{lemma}
\begin{proof}
Fix the history up to the visit. After each action we specify
a possible outcome of Nature's update. If no action is legal,
we have reached $\bot$. We first describe the outcomes and
then bound their joint probability.

\paragraph{The first two positions.}
If the controller leaves $s_a$ free, replace $ax$ by $s_a$.
If the controller occupies $s_a$ but leaves $e_0$ free, replace
$ax$ by $e_0$. The only off-tree neighbor of $s_a$ is now
$ax$. It is empty, since $ax$ was in the tree when the blockers
moved. Thus the next action either fails or leaves $s_a$ free,
in which case replacing $e_0$ by $s_a$ restores $S$.

Suppose instead that both $s_a$ and $e_0$ are occupied after the
move. If Nature holds, keeping them both occupied forces a swap.
Only $e_0$ can supply $s_a$, and $s_a$ can supply only $e_0$.
The remaining $q-2$ blockers then move on the path
$e_1,\ldots,e_{k-2}$, which has $h$ holes.

\paragraph{Getting the first hole into an odd position.}
A fully occupied path admits a motion to itself only if its
length in positions is even. Its first position and its only
neighbor must exchange blockers. Removing these two positions
and repeating proves the assertion.

Number the positions of a path starting at one. If its first
hole has even index, then after any legal motion within the
path the first hole has odd index. Indeed, suppose both indices
were even and let $i$ be the smaller. Positions $1,\ldots,i-1$
are full both before and after the move. Position $i$ is empty
on at least one side of the move, so crossing the boundary of
this prefix in one direction is impossible. Since the prefix
keeps the same number of blockers, no crossing in the other
direction is possible either. This would permute a full path
of $i-1$ positions, an odd number.

Apply this observation to $e_1,\ldots,e_{k-2}$ after the
controller moves. If its first hole has even index, let Nature
hold once. If the next move gives up either of the first two
positions $s_a,e_0$, use the opening argument. Otherwise the
swap is forced and the first hole now has odd index. When
the index was already odd we need no hold.

\paragraph{Sealing an odd group.}
Let $e_g$ be this first hole, with $g$ odd. The $g-1$ occupied
positions before it account for an even number of blockers.
The suffix $e_{g+1},\ldots,e_{k-2}$ therefore contains an odd
number. Insert $e_g$ and delete $s_{u_g}$. Both endpoint
spokes of $e_g$ are in the tree, so the exchange uses the
triangle through $z$. The rim edges $e_g$ and $e_{k-1}$ now
bound the suffix on either side, and the deleted spoke is on
the other side of $e_g$. All spokes at vertices of the suffix
remain in the tree. The suffix is sealed.

\paragraph{Removing the remaining holes.}
If the sealed run is full, the next action fails. Otherwise,
after any legal action, list its holes in order and choose
a median hole, taking either middle one in case of a tie.
The run still contains an odd number of blockers, so exactly
one side of this hole contains an odd number. Insert the edge
at the hole and delete its endpoint spoke on the other side.
Again both spokes were in the tree. The retained side is sealed
by the new tree edge at one end and its old boundary at the
other. This also works at an end hole, when one side is empty.
The retained run has at most half as many holes as before
(Figure~\ref{fig:cut}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.81cm,y=1cm,every node/.style={font=\small},
    cell/.style={circle,minimum size=5.6mm,inner sep=0pt,draw=ink},
    full/.style={cell,fill=ink,text=white},
    hole/.style={cell,fill=white,text=ink}]
\foreach \n/\y/\last in {1/1.8/8,2/.9/4,3/0/4}{
  \draw[ink] (1,\y)--(\last,\y);
  \foreach \j in {1,...,\last}{
    \pgfmathtruncatemacro{\ishole}{(\n==1 && (\j==3 || \j==5 || \j==6)) ||
        (\n==2 && \j==3) || (\n==3 && \j==4)}
    \ifnum\ishole=1
      \node[hole] at (\j,\y) {\j};
    \else
      \node[full] at (\j,\y) {\j};
    \fi
  }
}
\draw[rust,thick] (5,1.8) circle[radius=3.6mm];
\draw[rust,thick] (4,0) circle[radius=3.6mm];
\node[anchor=west] at (8.9,1.8) {Cut at the middle hole, 5.};
\node[anchor=west] at (8.9,.9) {Keep positions 1 to 4.};
\node[anchor=west] at (8.9,0) {After the move, cut at 4.};
\end{tikzpicture}
\caption{Cutting a sealed path at a hole. Filled circles are
occupied. Inserting edge $5$ leaves three blockers on the left
and two on the right. On the left the first two blockers swap
and the blocker on $4$ moves to $3$. Inserting $4$ now leaves a
full path of three positions, on which no legal move is possible.}
\label{fig:cut}
\end{figure}

\paragraph{Time and probability.}
The first cut leaves at most $h-1$ holes. After at most
$\lceil\log_2 h\rceil$ further cuts the number of holes is less
than one. Counting the possible hold, the first cut and the
round detecting deadlock gives at most $L$ rounds in all.
Giving up a guard takes at most three rounds including the
possible hold. On $W_k$ we have $r=k$ and $m=2k$, so every
specified outcome has conditional probability at least
$1/(4k^2)$ by~\eqref{eq:alpha}. This bound applies after
\emph{each} realized action, however the controller chose it.
Multiplying the conditional bounds gives $(4k^2)^{-L}$.

Finally fix an integer time and start a trial at the first
subsequent visit to the given near-star. Start each new trial
at the first visit at least $L$ rounds after the preceding
start. With $\delta=(4k^2)^{-L}$, the probability that $j$
trials occur and all avoid both $S$ and $\bot$ is at most
$(1-\delta)^j$ by conditioning at their starting times.
Let $j$ tend to infinity and take the union over the possible
integer times. This proves the last assertion without assuming
independence of visits.
\end{proof}

\subsection{How many blockers fit outside a tree?}

The isolated position in the opening example must be a hole.
More generally, each path component of $L_T$ with an odd
number of positions needs at least one hole. To find the
largest paired placement, we locate these paths and match
the rest of the positions.

Fix $T\ne S$. Deleting $z$ from $T$ leaves a forest on the rim.
Its components are consecutive \emph{segments}, some consisting
of a single vertex. Each segment has exactly one vertex whose
spoke lies in $T$. Call this vertex its \emph{root}. Without a
root the segment would be disconnected from $z$, and two roots
would give a cycle.

Call an off-tree rim edge a \emph{gap}. A \emph{chain} is a
maximal run of consecutive gaps, and its length is the number
of gaps. Since $T\ne S$, at least one rim edge belongs to $T$.
A chain of length $\ell$ passes through $\ell-1$ singleton
segments. Its two outer ends belong to segments of size at least
two. These segments can coincide, as when the rim forms one tree
path and a single gap joins its ends.

In $L_T$ all missing spokes meet one another at $z$ and form
a clique. Each meets at most one gap, since a rim vertex missing
its spoke must have a rim tree edge. The internal vertices of
a chain are singleton segments and hence have their spokes in
the tree. Thus the chain meets the clique exactly when an outer
end has a missing spoke. Call such a chain \emph{attached}.
Otherwise both ends are roots and the chain is \emph{free}.
Each free chain forms a path component of $L_T$. The missing
spokes and all attached chains form the \emph{main component}.
Write $f(T)$ for the number of free chains of odd length.

\begin{lemma}[Capacity]\label{lem:wheelcapacity}
For $T\ne S$, $f(T)\le\lfloor k/4\rfloor$. For even $2\le q\le k$, there exists a guarded $q$-set of off-tree edges partitionable into adjacent pairs exactly when $f(T)\le k-q$. If $f(T)>k-q$, every supplied $q$-blocker placement over $T$ is deadlocked.
\end{lemma}
\begin{proof}
If $k-q<f(T)$, some odd free chain is full. Its blockers would
have to permute a full path of odd size by adjacent steps,
which we have seen is impossible. This gives deadlock for every
placement, in particular ruling out a paired one.

To bound $f(T)$, consider the segments at the two ends of a free
chain. Both have size at least two, and the endpoint of each
is its root. They must be distinct, since one segment cannot
have two roots. For the same reason no such segment can serve
two free chains. Including the internal singleton segments,
a free chain of length $\ell$ therefore accounts for at least
$(\ell-1)+2+2=\ell+3$ vertices. The groups for different free
chains are disjoint and each has at least four vertices.

Now match consecutive positions on each free chain, leaving one
unmatched exactly when its length is odd. Pair the gaps of each
even attached chain internally. On an odd attached chain, pair
one end gap with an incident missing spoke and match the remaining
gaps consecutively. Different chains use different spokes. Pair
the remaining spokes arbitrarily in their clique. We have left
$f(T)$ positions unmatched in the free chains and at most one
in the main component, giving
\[
 \left\lfloor\frac{k-f(T)}2\right\rfloor
\]
pairs.

We need a pair containing a spoke. If none of these pairs does,
there is exactly one missing spoke and it was left unmatched.
With only one missing spoke there is only one rim tree edge.
The vertex missing its spoke thus meets a gap, on an even
attached chain. Pair the spoke with this gap and pair along
the chain, leaving its far end unmatched. The number of pairs
has stayed the same.

For even $q$, the displayed count is at least $q/2$ exactly
when $f(T)\le k-q$. Keep a pair containing a spoke and any
$q/2-1$ other pairs.
\end{proof}

\paragraph{A tree attaining the bound.}
Put $t=\lfloor k/4\rfloor$. Divide the first $4t$ rim vertices
in cyclic order into blocks of four. In each block number the
vertices locally from $1$ to $4$. Starting from $S$, replace
the spokes at $1$ and $4$ by the edges $12$ and $34$ in each
block. Leave the other spokes untouched. Each new edge attaches
one leaf, so the result is a tree. In every block the edge $23$
is an isolated off-tree position. This tree requires at least
$t$ holes, giving $q\le k-\lfloor k/4\rfloor$.

\subsection{Joining the paired configurations}

Fix an even budget $q=2j$, where $2\le q\le k-1$. Let $\PP_j$
consist of all guarded paired $q$-sets with connected complement.
Every member is movable. To connect these sets we will first
replace the occupied rim edges by spokes and then connect the
sets consisting entirely of spokes.

Here is a convenient way to check whether two sets have a common
tree. Write $C_k$ for the rim cycle. Delete a set $Y$ of rim
edges and the spokes at the vertices of a set $Z$. Call each
rim vertex outside $Z$ a \emph{survivor}. The graph remains
connected exactly when each component of $C_k-Y$ has a survivor.
Indeed, each component needs a spoke to $z$, and one suffices.

In a \emph{pair slide} we replace a pair $\{e,f\}$ in $B$ by
$\{f,g\}$, where $g\notin B$ is adjacent to $f$. Send $e$ to
$f$ and $f$ to $g$, and swap the blockers in every other pair.
The union of the old and new sets is $B\cup\{g\}$. Thus when
checking for a common tree we must still delete $e$, even though
the slide frees it.

\begin{lemma}[Connectivity by pair slides]\label{lem:wheellinks}
The link graph of $\PP_j$ is connected.
\end{lemma}
\begin{proof}
Fix a pairing of $B\in\PP_j$. Write $Y$ for its rim edges and
$Z$ for the endpoints on the rim of its occupied spokes. We will
use the strict inequality $k-|Z|>|Y|$, which follows from $q<k$.

\paragraph{Removing a rim edge from a mixed pair.}
Suppose a pair contains a rim edge $r$ and a spoke $s_v$.
Since $Y$ is nonempty, $C_k-Y$ has $|Y|$ components. Each has
a survivor and there are $k-|Z|$ survivors in all. Choose a
vertex $x$ in a component with at least two survivors, taking
$x$ itself to be one of them. Slide $\{r,s_v\}$ to $\{s_v,s_x\}$.
The union deletion costs this component one survivor and leaves
all other components unchanged. Hence the slide gives a link
and reduces $|Y|$ by one.

\paragraph{Making a mixed pair.}
Suppose there are no mixed pairs and there are $t\ge1$ pairs
of rim edges. Each such pair consists of the two rim edges
at a vertex $u_i$. List $u_1,\ldots,u_t$ in cyclic order. The
centers are distinct and nonconsecutive, since the pairs share
no edge. Each $u_i$ is a singleton component of $C_k-Y$ and
must be a survivor. The other components are the nonempty arcs
$A_i$ from $u_i+1$ through $u_{i+1}-1$, with $u_{t+1}=u_1$.
After accounting for the $t$ centers, the arcs together have
\[
 k-(q-2t)-t=k-q+t>t
\]
survivors. Some arc $A_i$ has at least two.

If its first vertex survives, slide the pair
$\{r_{u_i-1},r_{u_i}\}$ to $\{r_{u_i},s_{u_i+1}\}$.
The arc retains another survivor even after the union deletion.
If its last vertex survives, reverse the cyclic order and use
the same slide at that end.

If neither end survives, the spoke $s_{u_i+1}$ belongs to a
pair of spokes. Replace it in this pair by the spoke of an
interior survivor of $A_i$. For the union deletion a second
survivor remains. After the slide $u_i+1$ regains its spoke,
so the arc again has at least two survivors, one at its first
vertex. We can now make the mixed pair and then remove its
rim edge as above. Each slide keeps at least one spoke occupied.
Repeating leaves only spokes.

\paragraph{Connecting sets of spokes.}
If $q\le k-2$, a single slide can replace any occupied spoke by
any unoccupied one. Use a second occupied spoke as the retained
member of the pair, pairing the remaining spokes arbitrarily.
The union deletes at most $k-1$ spokes and leaves the rim intact.
Such replacements connect all the $q$-sets of spokes.

For $q=k-1$, a direct replacement would delete every spoke in
the union. Here $k$ is odd and at least five. Write $H_x$ for
all spokes except $s_x$. To reach $H_a$ for $a\ne x$, choose
a rim neighbor $b$ of $x$ different from $a$. Start with the pair
$\{s_a,s_b\}$ and use
\[
 H_x\longrightarrow H_x-s_a+xb
 \longrightarrow H_x-\{s_a,s_b\}+\{xb,s_x\}
 \longrightarrow H_a.
\]
The moving pair becomes $\{s_b,xb\}$, then $\{xb,s_x\}$,
then $\{s_x,s_b\}$. Each union deletes the single rim edge
$xb$ and all but one spoke. The rim remains a spanning path
on the rim vertices, and the surviving spoke joins it to $z$.
Thus all three slides give links.
\end{proof}

\subsection{Completing the wheel classification}

\begin{proof}[Proof of Theorem~\ref{thm:wheel}]
Suppose $q$ is even and $2\le q\le k-\lfloor k/4\rfloor$.
In particular $q<k$. Lemma~\ref{lem:wheelcapacity} gives a
guarded paired placement over every required tree. Its complement
contains that tree, so the occupied set belongs to $\PP_{q/2}$.
By Lemma~\ref{lem:wheellinks} the link graph is connected. At
each state in the region choose uniformly among the legal
destinations in this family. Lemma~\ref{lem:fibers} gives a win.

\paragraph{Starting at the star.}
All spokes are in $S$. Occupy $r_1,\ldots,r_q$ and pair them
consecutively. The rim edge $r_k$ stays unoccupied. By swapping
within each pair we can keep this set occupied until the tree
is $S-s_1+r_k$. This tree avoids the set, so the one-member
case of Lemma~\ref{lem:fibers} gives almost-sure arrival. Now
send the blockers on $r_1,r_2$ to $s_1,r_1$, respectively,
and swap the other pairs. This enters the guarded family, since
the current tree avoids the new set and Nature's next tree
will avoid it too.

\paragraph{Starting from any paired placement.}
A paired placement containing a spoke already belongs to the
region. If it uses only rim edges, at least one rim edge is
unoccupied. Renumber so a run of occupied edges starts at $r_1$
and $r_k$ is unoccupied. The edge $r_1$ must then be paired
with $r_2$. Again $S-s_1+r_k$ avoids the set, so the preceding
argument works from the current tree. In particular, one legal
move to a paired placement suffices from any supplied start,
whatever tree Nature produces after that move.

\paragraph{The excluded counts.}
Lemma~\ref{lem:one} excludes $q=0,1$. For odd $3\le q\le k-1$,
a win requires infinitely many visits to every near-star while
eventually avoiding $S$ and never deadlocking. Lemma~\ref{lem:odd}
gives this event probability zero even for a single fixed
near-star. At $q=k$ each legal action freezes the tree. For
even counts above the stated bound, the tree constructed with
$\lfloor k/4\rfloor$ isolated positions has more such positions
than holes. It is required, yet every placement there deadlocks.
\end{proof}

\subsection{Which supplied pairs win?}

For two blockers, pairing means simply occupying adjacent edges.
The proof above allows the controller to win as soon as it can
reach such a pair. Could it take several moves to do so? Between
two moves Nature can change the tree. We show that when the
first move cannot form a pair, these changes can isolate a blocker
before the controller gets another chance to pair them.

\Needspace{7\baselineskip}
\begin{theorem}[Supplied pairs on wheels]\label{prop:wheelpair}
On $W_k$ with $k\ge4$ and $q=2$, a supplied state is winning if and
only if some legal first motion puts the blockers on adjacent edges.
Equivalently, their starting positions are joined by a walk of
exactly three steps in the off-tree line graph. If the test fails,
every policy has positive probability of deadlock within six rounds.
\end{theorem}
\begin{proof}
Let $e,f$ be the occupied edges. In a three-step walk
\[
 e,\ x,\ y,\ f
\]
in $L_T$, read the first and last steps from the two ends.
They give $e\to x$ and $f\to y$. The middle step says exactly
that $x$ and $y$ are distinct and adjacent. Conversely, a motion
to adjacent positions gives this walk. Repetition is allowed,
so an adjacent pair itself passes the test by swapping.

Theorem~\ref{thm:wheel} and its proof give sufficiency. Suppose
the test fails. If no move is possible we are done. Otherwise
the two sources are disjoint, and the destinations of every
legal motion are disjoint as well. For $k\ge5$ we first consider
a move between two rim edges. We will then see how, within two
rounds, Nature can bring about this case or a deadlock.

\paragraph{A local trap for $k\ge5$.}
Number the rim locally modulo $k$, choosing the direction so
that one of the steps is
\[
 e=01\longrightarrow x=12.
\]
Write $f\to y$ for the other step. The vertex preceding $0$
is $-1$, joined to it by $(-1)0$. Since $f$ is disjoint from
$e$, we have $y\ne e$. Both rim edges at $1$ are off the tree,
so $s_1$ must be in the tree. We will put the other edges at
$0$ and $2$ in the tree as well, leaving just $e,x$ available
in this part of the rim.

\emph{First round, at vertex $2$.}
At least one of $s_2,23$ belongs to the tree, since $12$ is
off the tree. If both belong, let Nature hold. Otherwise insert
the missing one, which is unoccupied because $y$ is disjoint
from $x$. Delete the first edge on the old tree path from $3$
to $z$. Indeed, $2$ was a leaf attached to $z$ if $23$ was
missing, and a leaf attached to $3$ if $s_2$ was missing.
In either case the insertion closes a cycle through that path.
Its first edge is $s_3$ or $34$. For $k\ge5$ neither meets
$0,1,2$, so this operation leaves the edges at $0$ unchanged.

\emph{Second round, at vertex $0$.}
The blocker on $x$ can now move only to $e$. The other blocker
cannot reach $x$ from $y$ because $x$ and $y$ are disjoint.
If one of $s_0,(-1)0$ is off the tree, call it $a$. The second
blocker cannot land on $a$ either. Indeed, a step $y\to a$
would mean that $a$ and $y$ are adjacent. Since $a$ was already
off the tree at the start, $e\to a$ and $f\to y$ would have
passed the original test.

Unless play has deadlocked, we can now put both $s_0$ and
$(-1)0$ in the tree by the first-round argument, with $-1$
in place of $3$. If an insertion is needed, the deleted edge
is $s_{-1}$ or $(-1)(-2)$. Neither meets $0,1,2$ for $k\ge5$.

\emph{Third round and detection.}
The component containing $e$ now consists of $e,x$ alone, with
one blocker on $e$ and the other outside the component. The
next legal move sends the first blocker to $x$ and leaves $e$
free. Insert $e$ and delete $s_0$ from the triangle on $z,0,1$,
as in Figure~\ref{fig:trap}. Every neighbor of $x$ now belongs
to the tree, so the fourth round detects deadlock.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},>=stealth]
\foreach \a/\offset in {1/0,2/7.0}{
 \begin{scope}[xshift=\offset cm]
  \coordinate (z) at (0,1.5);
  \foreach \v in {0,1,2,3,4}{\coordinate (u\v) at (1.1*\v-2.2,0);}
  \draw[ink,very thick] (u0)--(u1) (u3)--(u4) (u2)--(z)--(u3);
  \ifnum\a=1
   \draw[ink,very thick] (z)--(u1);
   \draw[rust,ultra thick,dashed] (u1)--node[below=3pt] {$e$}(u2);
   \draw[gray,densely dotted,thick] (u2)--node[below=3pt] {$x$}(u3);
   \node at (0,-.95) {Only $e$ and $x$ are available here};
  \else
   \draw[gray,densely dotted,thick] (z)--(u1);
   \draw[ink,very thick] (u1)--node[below=3pt] {$e$}(u2);
   \draw[rust,ultra thick,dashed] (u2)--node[below=3pt] {$x$}(u3);
   \node at (0,-.95) {The blocker on $x$ cannot move};
  \fi
  \foreach \v/\name in {0/-1,1/0,2/1,3/2,4/3}{
    \node[draw,circle,fill=white,inner sep=1pt] at (u\v) {$\name$};}
  \node[draw,circle,fill=white,inner sep=1pt] at (z) {$z$};
 \end{scope}}
 \draw[->,thick] (2.6,.7)--(4.3,.7);
\end{tikzpicture}
\caption{Isolating a blocker on the rim. Solid edges belong to the
tree, the dashed edge is occupied and the dotted edge is free.
After the blocker moves from $e=01$ to $x=12$, Nature can insert
$e$ and delete the spoke $s_0$. The blocker on $x$ then has no
move. Only the local edges are shown.}
\label{fig:trap}
\end{figure}

\paragraph{When no blocker moves between rim edges.}
At least one source is a rim edge, since two spokes meet. If
both sources were rim edges, their destinations would both be
spokes and hence adjacent. Thus one blocker moves to a spoke
and the other to a rim edge, say
\[
 e\to s_b,\qquad s_a\to h,
\]
where $e$ is a gap at $b$ and $h$ a gap at $a$. There are
exactly two missing spokes. With a third one, the blocker on
$s_a$ could move to it while the other moved to $s_b$. Each
of $a,b$ is missing its spoke and meets a gap, so its other rim
edge must be in the tree. Both vertices are leaves. Also $e$
misses $a$ by disjointness of the sources, and $h$ misses $b$
by disjointness of the destinations.

\emph{The usual response.}
Consider inserting the now unoccupied $s_a$ and deleting the
tree edge at $a$. This produces a near-star whose off-tree
path starts at $s_b$ and continues through $e$. The occupied
positions $s_b,h$ are nonadjacent. On a path, a three-step
walk between nonadjacent positions exists exactly at distance
three. Unless $h$ is at this distance from $s_b$, make the
exchange. The test still fails, and both spokes at the ends of
$h$ now belong to the tree. Any next legal action must send the
blocker on $h$ to another rim edge, so the local trap applies.

\emph{The distance-three exception.}
Suppose the proposed exchange would make the test pass. Let
Nature hold instead. To see the effect, number the rim so that
$b=0$ and $e=01$. Distance three on the proposed near-star
path means $h=23$, so $a=2$ or $3$. If $a=3$, the two original
rim tree edges would be $34$ and $(-1)0$. Then $12$ was
available, and $e\to12$, $s_a\to h$ would already have passed
the test. Hence $a=2$ and the old rim tree edges are $12$
and $(-1)0$.

After the hold the positions $s_b,h$ still fail the test.
The blocker on $s_b$ can move only to $s_a$ or $e$. In the
first case, the other blocker cannot end adjacent to $s_a$.
The only gap there is $h$ itself, and $s_b$ misses $h$.
In the second case, $s_a$ misses $e$, and a move from $h$
to a gap adjacent to $e$ would have allowed the original
blockers to occupy that gap and $h$.

A move between rim edges now gives the local trap. The only
other legal action reverses the two steps, returning to $s_a,e$.
Insert $s_b$ and delete $(-1)0$. The new near-star path starts
at $s_a$ and runs through $23,34,\ldots,01$. The distance to
$e$ is $k-1\ge4$, and both endpoint spokes of $e$ are in the
tree. The exception cannot repeat. We have used at most two
rounds before the four-round trap.

\paragraph{The four-rim wheel.}
For $k=4$, closing one end of the two-edge path can disturb
the other. We check these states directly. Give the spokes
labels $1,2,3,4$ and the rim edges labels $5,6,7,8$ in cyclic
order, starting with label $5$ on the edge joining $1$ to $2$.
A string lists edge labels, so $57$ denotes the pair of rim
edges with labels $5$ and $7$.

The table gives one representative of each class of failed
states under rotations and reflections of the rim. The last
column counts the states in the class. A dash in the destination
column means deadlock. Otherwise the destination set is forced,
and the indicated update leads to the given earlier row after
a symmetry of the rim.
\[
\begin{array}{c@{\quad}ccccc@{\quad}r}
\toprule
 &T&B&\text{only destination}&\text{delete, insert}&
       \text{next row}&\text{count}\\
\midrule
 A&3468&57&-&-&-&4\\
 B&2357&46&-&-&-&8\\
 C&2378&45&16&8,5&B&8\\
 D&2457&38&16&4,3&B&8\\
 E&1238&46&57&3,6&A&8\\
 F&2345&68&17&\text{hold}&E&8\\
 G&2358&46&17&\text{hold}&C&8\\
 H&2456&38&17&5,8&D&8\\
 I&1234&68&57&1,8&F&2\\
\bottomrule
\end{array}
\]

For example, in row C the only destination is $16$. Deleting
$8$ and inserting $5$ gives tree $2357$ with blockers on $16$.
Reflecting the rim by interchanging $1,4$ and $2,3$ gives row B.

To check completeness, group the trees by their number of
spokes. There are $16$ trees with one spoke, since we can
choose that spoke and the omitted rim edge independently.
With two spokes, each of four adjacent spoke pairs allows
three rim forests and each of two opposite pairs allows four.
With three spokes there are four choices of the missing spoke
and two ways to attach its endpoint. The star has all four.

For each tree, join two of the four remaining edges when they
meet. With one tree spoke we obtain a triangle with the fourth
vertex attached to one or two triangle vertices. All six pairs
pass. With three tree spokes we get a path, and with four a cycle.

For two adjacent tree spokes, take $1,2$ as their labels. Edge
$5$ must be a gap. The other gap can be $6,7$ or $8$. The
middle choice gives a triangle with an isolated vertex, and
the other two give paths. For opposite tree spokes $1,3$,
vertices $2,4$ each attach to $1$ or $3$. Attaching both to
the same vertex gives a cycle in the off-tree line graph, and
attaching them to different vertices gives a path. Thus the
$20$ trees with two spokes give twelve paths, four cycles and
four triangles with an isolated vertex.

On a four-vertex path or cycle just the two pairs at distance
two fail. On a triangle with an isolated vertex the three pairs
containing that vertex fail. Thus the number of failures is
\[
 12\cdot2+4\cdot2+4\cdot3+8\cdot2+2=62.
\]
This is the sum of the sizes of the disjoint classes in the
table. Rows A and B are deadlocked, and the indicated updates
from every other row reach one of them in at most three rounds.

In all cases the specified update follows the controller's
action and is a feasible exchange or a hold. By~\eqref{eq:alpha}
each has conditional probability at least $1/(4k^2)$. Thus a
failed test gives probability at least $(4k^2)^{-6}$ of deadlock
within six rounds under every policy. This rules out an
almost-sure win.
\end{proof}

\paragraph{How often does a supplied pair win?}
At $T_0=S$, the graph $L_S$ is a cycle on $k$ positions.
A walk of three steps has displacement $1,-1,3$ or $-3$
modulo $k$. For $k\ge7$ these give four distinct destinations
from each position. Each unordered pair is counted twice, so
$2k$ pairs win. The fraction of winning pairs is
\[
 \frac{2k}{\binom{k}{2}}=\frac{4}{k-1}.
\]
Thus a uniformly chosen pair has a vanishing chance of being
a winning start as $k$ grows, even though the controller can
always choose a winning pair.

For $k=4,5,6$ the same displacement test gives $4,10,9$ winning
pairs, respectively. On $W_6$ the six adjacent pairs and three
opposite pairs win. Figure~\ref{fig:starts} shows one of the
opposite pairs and one of the six losing pairs. At a near-star,
$L_T$ is a path on $k$ positions. The winning pairs are those
at distance one or three, giving $(k-1)+(k-3)=2k-4$ pairs.

\section{Mixing with a fixed number of blockers}\label{mixing}

Lemma~\ref{lem:fibers} tells us which trees return. How often
does each one appear, and how long does it take for the distribution
of the walk to approach its limit? The answers depend on the
policy. We give a policy for which all compatible pairs of a tree
and an occupied set have equal weight. A tree then gets one
share of the total mass for each set it avoids.

Let $G$ be any finite connected simple graph and $\PP$ any
family satisfying the hypotheses of Lemma~\ref{lem:fibers}.
Write $\mathcal X=\RR(\PP)$ for the set of compatible pairs,
$s=|\mathcal X|$ and $M=\binom m q$. From $(T,B)$ propose a
uniformly random $q$-subset $C$ of the entire edge set. Accept
the proposal if $C\in\PP$, $C$ avoids $T$ and there is a motion
from $B$ to $C$. On rejection use a motion from $B$ to itself.
Nature updates the tree in either case. A rejected proposal
therefore costs a round. We track the occupied set, ignoring
the labels of its blockers.

A law is \emph{stationary} if one round preserves it. The
\emph{total variation distance} between two laws is half the
sum over the states of the absolute differences of their
probabilities. The \emph{mixing time} at accuracy $\varepsilon$
is the first round from which this distance to the stationary
law stays at most $\varepsilon$ for every allowed start.
Logarithms are natural unless a base is shown.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:mixing}
The chain has the uniform stationary law on $\mathcal X$. Set
\[
 A=2r+3M^3 m^{2q}\bigl(2r+M(M+4)\bigr).
\]
For $0<\varepsilon<1$, from every state in $\mathcal X$ the distance
to stationarity is at most $\varepsilon$ after
$\lceil A(\log s+2\log(1/\varepsilon))\rceil$ rounds and at all later
times. In particular this is polynomial in $m$ and $\log(1/\varepsilon)$
for fixed $q$.
\end{theorem}

\paragraph{Why the order of the updates matters.}
For fixed $B$ the tree can mix within its fiber. To pass from
one fiber to the next we also need to know how many trees they
share. This suggests splitting the variance of a function into
the average variance within fibers and the variance of their
means, as in Jerrum et al.~\cite[identity~(4)]{jstv}.

The two updates always occur in the same order. A related
example is a systematic scan in Gibbs sampling, where one
resamples each coordinate in turn conditional on the others.
Each such update averages over the chosen coordinate. Applying
it twice has the same effect as applying it once, and it acts
as an orthogonal projection in the space of functions where
the inner product is the mean of the product under the stationary
law~\cite{scan}. Our motion step
need not have this property. We will bound the decrease in
squared norm over one whole round.

\paragraph{How many trees can two fibers share?}
Write $s_B=|\Om(G-B)|$. Suppose we delete an edge $e$ from a
connected spanning subgraph of $G$ and the subgraph stays
connected. Fix a path between the ends of $e$ avoiding $e$.
Map a tree containing $e$ to one avoiding it by deleting $e$
and inserting the first path edge crossing the resulting cut.
Leave trees avoiding $e$ unchanged. Each image has at most
$r$ preimages containing $e$, one for each possible inserted
edge, and one further preimage, itself. Since a deletion is
possible, $r+1\le m$.

For a link $BC$ the graph left after deleting $B\cup C$ is
connected. We may therefore delete these edges one at a time
and lose a factor of at most $m$ at each deletion. There are
at most $2q$ deletions, and $s\le M|\Om(G)|$, so the number
$s_{BC}$ of common trees satisfies
\begin{equation}\label{overlap}
 s_{BC}:=|\Om(G-(B\cup C))|\ \ge\
 |\Om(G)|m^{-2q}\ \ge\ s/(M m^{2q}).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:mixing}]
Let $R$ be the motion step and $P$ the tree update. As operators
on real functions, they give the conditional expectation of
the function after the indicated step. The operator for one
round is $RP$, since after moving the blockers we evaluate
the expected value $Pf$ at the resulting pair.

Each factor is a symmetric stochastic matrix. For $R$, the
probability of a move to a distinct legal destination is $1/M$
in either direction, since we can invert the motion. For $P$,
the reverse exchange deletes to the same two-component forest
and has exactly the same choices for reinsertion. Thus each
step preserves uniform mass, and so does their product, even
though the product need not be symmetric.

\paragraph{Variation within a fiber.}
Use the uniform inner product
$\langle f,g\rangle=s^{-1}\sum_{x\in\mathcal X}f(x)g(x)$
and the norm $\|f\|^2=\langle f,f\rangle$.
Write $\operatorname{Var}(f)$ for the mean squared deviation
of $f$ from its mean. For a symmetric stochastic matrix $K$
define its \emph{energy} by
\[
 \mathcal E_K(f)=\langle f,(I-K)f\rangle
 =\frac1{2s}\sum_{x,y} K(x,y)(f(x)-f(y))^2 .
\]
This measures how much $f$ changes across a step of $K$.
Let $b_B$ be the mean of $f$ in fiber $B$. The average of
the within-fiber variances, weighted by the fiber sizes, is
\[
 V=\frac1s\sum_{(T,B)\in\mathcal X}(f(T,B)-b_B)^2.
\]

In a connected graph the acyclic edge sets form its
\emph{graphic matroid}. Its bases, the maximal acyclic sets,
are the spanning trees, and their common size $r$ is its rank.
With $B$ fixed, the exchange part of $P$ removes a uniform
edge from a basis of $G-B$ and chooses a uniform completion
to a basis, including the old one. This is the \emph{down-up
walk} on these bases.

For a symmetric chain the \emph{spectral gap} is one minus
the largest eigenvalue on functions of mean zero. The down-up
walk just described has gap at least $1/r$ by
Anari et al.~\cite[Theorem~1.1 and Section~1.1]{anari},
applied to the uniform law on the bases of a rank-$r$ matroid.
The extra hold replaces each eigenvalue $\lambda$ by
$(1+\lambda)/2$, so the gap for $P$ in the fiber is at least
$1/(2r)$. Expanding $f-b_B$ in an orthonormal eigenbasis there
bounds its mean square by $2r$ times its energy. A singleton
fiber contributes zero. Averaging over fibers gives
\begin{equation}\label{within}
 V\le 2r\mathcal E_P(f).
\end{equation}

\paragraph{Variation between fibers.}
For a link $BC$ and a common tree $T$, write
\[
 b_B-b_C=(b_B-f(T,B))+(f(T,B)-f(T,C))+(f(T,C)-b_C).
\]
Square, bound by three times the sum of the three squares
and average over the $s_{BC}$ common trees. Before division
by $s_{BC}$, the first and last squares together sum to at
most $sV$. The middle squares sum to at most
$sM\mathcal E_R(f)$, since both directions of each motion
have weight $1/M$. By~\eqref{overlap},
\[
 (b_B-b_C)^2\le 3M m^{2q}(V+M\mathcal E_R(f)).
\]
A path between two fibers has length at most $M$ if we use
no vertex twice. Telescoping along such a path bounds the
squared range of the means by $M^2$ times the largest squared
difference across a link. The variance of the means under
weights $s_B/s$ is at most this squared range, and is zero
for a single fiber. Adding $V$ gives
\begin{equation}\label{twoenergy}
 \operatorname{Var}(f)
 \le V+3M^3m^{2q}(V+M\mathcal E_R(f)).
\end{equation}

\paragraph{Loss in one round.}
Put $D=\|f\|^2-\|RPf\|^2$. The eigenvalues of $P$ lie in
$[0,1]$ because it holds with probability at least $1/2$.
The proposal $C=B$ ensures that $R$ keeps the occupied set
with probability at least $1/M$, so its eigenvalues lie in
$[2/M-1,1]$. Indeed, after subtracting the guaranteed holding
probability times the identity and rescaling, we have a symmetric
stochastic matrix with eigenvalues in $[-1,1]$. If the holding
probability is one the assertion is immediate.

Split $D$ at $\|Pf\|^2$. Using
$1-\lambda^2=(1-\lambda)(1+\lambda)$ in the eigenbasis of
each factor, and $(1-\lambda)^2\le1-\lambda$ for $0\le\lambda\le1$,
we obtain
\[
 D\ge\mathcal E_P(f)+\tfrac2M\mathcal E_R(Pf),
 \qquad \|f-Pf\|^2\le\mathcal E_P(f).
\]
The first inequality controls the motion energy of $Pf$, while
\eqref{twoenergy} calls for that of $f$. Split $f=Pf+(f-Pf)$
in the energy formula and use $\mathcal E_R(g)\le2\|g\|^2$ to get
\[
 \mathcal E_R(f)\le2\mathcal E_R(Pf)+4\|f-Pf\|^2\le(M+4)D.
\]
Substitution in~\eqref{within} and~\eqref{twoenergy} yields
$\operatorname{Var}(f)\le AD$. For mean-zero $f$ the variance
is $\|f\|^2$, so $RP$ reduces the norm by a factor of at most
$\sqrt{1-1/A}$.

The density of a law relative to uniform mass is $s$ times its
probability at each state. Its difference from the constant
function $1$ has mean zero and evolves by the transpose of $RP$.
The transpose has the same operator norm on this invariant
subspace. Starting at one state, the initial difference has
norm $\sqrt{s-1}$. Cauchy--Schwarz bounds total variation
distance by half the norm, so after $t$ rounds the distance
is at most
\[
 \tfrac12\sqrt{s-1}\,(1-1/A)^{t/2}
 \le \tfrac12\sqrt{s-1}\exp(-t/(2A)).
\]
This gives the stated time. For fixed $q$, $M\le m^q$ and
$s\le M2^m$, so both $A$ and $\log s$ are polynomially bounded
in $m$.
\end{proof}

\paragraph{Two and three blockers on $K_n$.}
For a required tree $T$, let $v_q(T)$ count the compatible
members of the family in Proposition~\ref{prop:small}. Write
$D_T=\{v\in V\setminus\{z\}:zv\notin T\}$, put $a=|D_T|$ and
let $d_0(v)$ count the off-tree rim edges at $v$. Counting the
forms $A,M$ for pairs and $O,Y,D$ for triples gives
\begin{align*}
 v_2(T)&=\binom a2+\sum_{v\in D_T}d_0(v),\\
 v_3(T)&=\binom a3+\sum_{v\in D_T}\binom{d_0(v)}2+
 |\{uv\in E\setminus(T\cup S):u,v\in D_T\}|.
\end{align*}
Here $\binom ij=0$ for $i<j$. The stationary mass of $T$ is
$v_q(T)/s$. By the ergodic theorem for finite irreducible
Markov chains, this is also the almost-sure limit of the
fraction of rounds spent at $T$.

On $K_5$ a near-star has one missing spoke and two available
rim edges at its endpoint, so $v_2(T)=2$ and $v_3(T)=1$.
A star centered at a rim vertex misses three spokes. It allows
three pairs of spokes and six mixed pairs, giving $v_2(T)=9$.
Thus even for two blockers the two trees have different
limiting frequencies. A finite initial period before entry
does not affect these frequencies.

\subsection{Mixing from supplied states on a complete graph}

The bound in Theorem~\ref{thm:mixing} starts inside the family.
For $K_n$ we can include the time needed to reach it.

\begin{corollary}\label{entrytime}
For $K_n$ with $n\ge5$ and $2\le q<c$, there is a stationary
selecting policy that converges from every supplied state to the
uniform law on the compatible pairs of the family constructed for
that budget. For fixed $q$ the mixing time is polynomial in $n$
and $\log(1/\varepsilon)$.
\end{corollary}
\begin{proof}
For the family constructed in
Sections~\ref{sec:small}--\ref{sec:saturated}, use the entry
rule of Lemma~\ref{lem:entry} outside its region and the proposal
rule of Theorem~\ref{thm:mixing} inside. The latter gives
positive probability to every legal destination in the family,
so Lemma~\ref{lem:fibers} still gives selection.

With $d,\rho$ as in Lemma~\ref{lem:entry}, allow
\[
 (d+1)\left\lceil 2^d\rho^{-1}\log(2/\varepsilon)\right\rceil
\]
rounds for entry. The tail bound and $1-x\le e^{-x}$ put the
probability of a later entry at most $\varepsilon/2$. Add
the time in Theorem~\ref{thm:mixing} at accuracy $\varepsilon/2$.
Conditional on any entry time and state within the first
allowance, the distance at the end is at most $\varepsilon/2$.
The remaining event contributes at most its probability to
the distance. Averaging gives the claim.

Both allowances count rounds. For fixed $q$ one can also find
the shortest routes by enumerating the at most $M$ occupied
sets and testing for motions between them.
\end{proof}

\section{Further questions}

For every even $q$ in the range of Theorem~\ref{thm:wheel}, a
supplied placement on a wheel wins if one legal move can put
the blockers in adjacent pairs. By Theorem~\ref{prop:wheelpair}
this condition is necessary when $q=2$. Is it necessary for
$q\ge4$ as well?

The policy in Theorem~\ref{thm:mixing} proposes a whole new
occupied set in each round. When $q$ is large, it may reject
most proposals. Can a policy that changes only a few occupied
positions at a time mix in a number of rounds polynomial in
$m$ and $q$? How quickly can we mix the individual blocker
labels as well?

\appendix
\section{Choosing intermediate edges for two motions}\label{app:route}

The difficulty in routing the blockers in two motions is that
several of them may need the same intermediate edge. We first
express the requirement of distinct intermediate edges as an
inequality. We then count how many edges of $K_n$ can still
serve after the tree edges have been removed.

\begin{proof}[Proof of Lemma~\ref{route}]
Fix $T$ and let $B,C$ be the starting and target sets. As in
Section~\ref{sec:hall}, $U=U(T)$ and $\NN$ denotes the
neighborhood in $L_T$. We claim that a route of exactly two
motions exists if and only if
\begin{equation}\label{eq:twocut}
 |\NN(X)\cap\NN(Y)|\ \ge\ |X|+|Y|-q
              \qquad(X\subseteq B,\ Y\subseteq C).
\end{equation}

Use three layers, one copy each of $B,U,C$. Draw an arc from
a position to each adjacent position in the next layer. A
path through the layers gives the two steps of one blocker.
The desired routing consists of $q$ paths sharing no vertex.
In particular, two blockers may use the same edge of $K_n$
at different times, since its copies in different layers are
distinct.

To apply the integral max-flow min-cut theorem, split each
vertex into an entrance and an exit joined by an arc of capacity
one. Add a source feeding the first layer and a sink receiving
the last. Give every other arc capacity $q+1$. A cut separates
the source from the sink by removing arcs. Cutting the $q$
unit arcs of the first layer suffices, so a minimum cut uses
only unit arcs. We can therefore count removed vertices in
the three layers.

If $X$ and $Y$ survive in the first and last layers, we have
removed $2q-|X|-|Y|$ vertices there. In the middle we must
remove all of $\NN(X)\cap\NN(Y)$, and removing just these
vertices suffices. Thus for each $X,Y$ the smallest such cut
has size
\[
 2q-|X|-|Y|+|\NN(X)\cap\NN(Y)|.
\]
All cuts have size at least $q$ exactly under~\eqref{eq:twocut}.
Integrality then gives the $q$ paths.

Take nonempty $X,Y$ and put $x=|X|$, $y=|Y|$. Let $A,D$ be
the sets of endpoints in $K_n$ of the edges in $X,Y$, respectively.
Write $a=|A|$, $b=|D|$ and interchange the two sides if needed
so $a\le b$. It usually suffices to count $\min(x,y)$ common
neighbors, since $x,y\le q$. If $x=y=1$, or either set is
empty, the right side of~\eqref{eq:twocut} is nonpositive.

\paragraph{Disjoint endpoint sets.}
Every off-tree edge from $A$ to $D$ is a common neighbor.
Of the $ab$ possible edges, at most $a+b-1$ belong to $T$,
since those edges form a forest on $a+b$ vertices. There
remain at least
\[
 (a-1)(b-1)\ge\binom a2\ge x
\]
common neighbors.

\paragraph{When $D$ misses at most one vertex.}
Call an edge \emph{isolated in $Y$} if it belongs to $Y$ and
meets no other member of $Y$. Every edge in $U$ meets $D$,
so precisely the isolated members of $Y$ are absent from
$\NN(Y)$. They form a matching, a set of edges with disjoint
endpoints, of size $i\le\lfloor n/2\rfloor$.

The proof of Lemma~\ref{lem:hall} gives
\[
 |\NN(X)|\ge\min(c,x+n-4).
\]
If $\NN(X)=U$, the same bound for $Y$ gives at least $y$
common neighbors. Otherwise we can lose up to $n-4$ members
of $\NN(X)$ and still have $x$ left. The only cases with
$i>n-4$ are $n=5,6$ and $i=\lfloor n/2\rfloor$. Then $Y$
is just this matching, since at most one vertex lies outside
its endpoints.

For $x\ge2$ choose two edges of $X$. If they meet, their
combined neighborhood has size at least $c-\binom{n-3}2$,
since only edges avoiding all three endpoints can be missed.
If they are disjoint, they can also miss themselves, giving
at least $c-2-\binom{n-4}2$ neighbors. Both bounds are at
least $2i$ for $n=5,6$. Deleting the $i$ isolated members
leaves at least $i=y$ neighbors.

For $x=1$ the single edge has at least $n-3$ neighbors. At
most two can belong to a matching, one at each endpoint.
This leaves at least one for $n=6$. For $n=5$ we have $y=2$,
so $x+y-q$ is positive only when $q=2$. We return to this
case below.

\paragraph{Overlapping endpoint sets with $n-b\ge2$.}
Put $t=|A\cap D|\ge1$, $p=a-t$ and $d=b-a$. We first count
edges meeting both endpoint sets, allowing for the moment an
edge to count itself as a neighbor. Such an edge either meets
$A\cap D$ or joins $A\setminus D$ to $D\setminus A$.
The two differences have sizes $p$ and $p+d$. After discarding
at most $n-1$ tree edges, the number of candidates is at least
\[
 \frac{t(2n-t-1)}2+p(p+d)-(n-1)
       =\binom a2+H,\qquad
 H=(t-1)(n-b-1)+\binom p2+d(a-1).
\]

A candidate fails the adjacency test only if it is isolated
in $X$ or in $Y$. Let $i_X,i_Y$ count such candidates on
the respective sides. A candidate in $X$ has both endpoints
in $A$ and must meet $D$, so it uses a vertex of $A\cap D$.
The isolated members have disjoint endpoints. Applying the
same argument to $Y$ gives
\[
 i_X\le\min(t,\lfloor a/2\rfloor),\qquad
 i_Y\le\min(t,\lfloor b/2\rfloor).
\]
A set with exactly three endpoints has no isolated member.

Suppose $a\ge3$. We show that $H$ covers the $i_Y$ exclusions.
Since $n-b\ge2$, we have $H\ge t-1$. If $p\ge2$ or $d\ge1$
we gain at least one more, giving $H\ge t\ge i_Y$. Otherwise
$b=a\le t+1$ and $t\ge2$, so
$i_Y\le\lfloor b/2\rfloor\le t-1$.

For the other exclusions we have $\binom a2-x\ge i_X$.
Indeed, if $i_X>0$ then $a\ge4$, and one isolated edge
already rules out all $2(a-2)$ edges from its two ends to
the other endpoints of $X$. This is at least $\lfloor a/2\rfloor$.
Subtracting both exclusions therefore leaves at least $x$
common neighbors.

If $a=2<b$, then $i_X\le1$. For $b=3$ we have $i_Y=0$ and
$H\ge1$. For $b\ge4$ we have $H\ge t-1+2\ge i_X+i_Y$.
The case $a=b=2$ has $x=y=1$. This proves~\eqref{eq:twocut}
except possibly when $(n,q)=(5,2)$.

\paragraph{A third motion on five vertices.}
A failed cut now requires a single edge on one side whose only
two neighbors form the disjoint pair on the other. Of the six
other edges meeting the singleton edge, four must be tree edges.
The two remaining edges are disjoint, so each endpoint of the
singleton has tree degree two. The fifth vertex, outside the
two neighbors' endpoints, is joined in $T$ to both ends of
the singleton. Thus up to renaming the tree is the path
$12,23,34,45$, the singleton is $24$ and the matching is
$\{14,25\}$.

To avoid this cut on either side, first move $B$ to a pair
omitting $24$ and different from $\{14,25\}$. Choose a source
other than $24$ and send it to a neighbor in $\{13,15,35\}$.
Each of the five possible sources has such a neighbor. The
other source has at least two neighbors other than $24$,
since $24$ has two neighbors and every other edge has at least
three. It can therefore avoid the destination just chosen.
The new pair can occur on neither side of the failed cut,
so two further motions suffice.
\end{proof}

\Needspace{25\baselineskip}

\small
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}%
  \setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}}
\bibliographystyle{plain}
\bibliography{references}
\end{document}